\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{RGB}{23,65,87}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Congruences of real exponentiation and Kneser tetration},
 pdfauthor={Etsuo Kato},pdfkeywords={partial algebra, congruence, exponentiation, Kneser tetration}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\title{\bfseries\color{ink}Congruences of real exponentiation\\and Kneser tetration}
\author{Etsuo Kato}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We study a partial operation $K(b,t)$ on the positive reals with admissible bases $b>\lambda>1$. Assume separate continuity, strict increase in height, $K(b,0+)=1$ and $K(b,1)=b$. We prove that every weak congruence other than equality identifies all admissible bases. The least such congruence is generated as an equivalence relation by the fixed-height images. This least congruence collapses the entire output interval exactly when no positive height gives a constant function of the base. A nonidentity congruence preserving definedness exists exactly when one such constant is $\lambda$. We determine sharp uniform bounds for separating inputs by the definedness of chains of applications. Growth at every positive height gives depth three, as for Kneser tetration. When separation is possible and distinct bases have distinct right germs at zero, the sharp bound is six. It drops to five if every input, used as a height, can yield an admissible base in one step. All three bounds hold with positive rational parameters and are sharp even with real parameters. Without the germ hypothesis, a single family can have finite but unbounded separation depths. We also compute the six congruences of ordinary exponentiation on the positive reals.
\end{abstract}\smallskip\small


\par\normalsize

\section{Introduction}\label{sec:1}

A quotient of a numerical operation must give the same output class for every allowed choice of representatives. For example, a quotient of group division $(x,y)\mapsto xy^{-1}$ determines a quotient of the group, since the identity, inverse and product can all be expressed using division. For real exponentiation and tetration the base and the height play different roles, yet one number can occupy either position. We ask how much information a quotient can discard under this reuse of outputs.

For a partial operation, an additional observation is available. One can ask whether a proposed base is admissible. We use congruence in the sense of universal algebra. Burmeister~\cite[Section~1, Proposition 1.15]{Burmeister} calls the additional requirement of preserving definedness closedness. We follow Kracht's terminology of weak and strong congruences~\cite[Section~3 and Theorem 5, author manuscript]{Kracht}. The general characterization by definedness of unary polynomials supplies a qualitative framework. Our main theorem computes the obstruction in a class of real operations by inspecting the functions $b\mapsto K(b,t)$ at single heights.

Consider the normalized family in Section~\ref{sec:2}. Every nonidentity weak congruence identifies a pair of different bases. The main step shows that this forces the whole base interval into a single class, even if the two height functions agree on an initial interval. First we produce a class containing a right ray. We then move its lower endpoint using the normalization at height one. The resulting classification uses neither a functional equation nor any regularity of the equivalence relation.

For Kneser tetration the optimal uniform depth of a definedness test is three. The key is to choose a base so that the two outputs, used in turn as bases, attain the admissibility threshold at different heights. This works even when the threshold height oscillates with the base.

A second approach uses the behavior near height zero. Distinct right germs allow us to move any two distinct bases to nearby values just above one. When the threshold function is nonconstant, one further application of $w\mapsto K_d(w)$ with a suitable fixed $d$ places these values at bases with different threshold heights. Including the two steps needed to observe that difference gives four steps for bases. Reaching the base interval from arbitrary inputs costs one or two additional steps. Theorems~\ref{res:4.8} and~\ref{res:4.9} show that both totals are sharp. Theorem~\ref{res:4.11} exhibits unbounded depths when large bases share an initial segment.

For the Kneser family we use the joint regularity and large-base estimates in~\cite[Theorems~D and~E]{KatoAbel}. The first-order recovery of arithmetic in~\cite[Theorem~F]{KatoAbel} concerns the ternary graph. Here the question is compatibility with a partial operation. First-order definitions may use equality and negation in ways that need not descend to a quotient. Likewise, preserving two relations of equality between Abel differences~\cite{KatoScale} concerns maps of points preserving observations. Our proof uses neither reconstruction nor the rigidity theorem of~\cite{KatoScale}.

For exponentiation with bases restricted to $B$, a different question arises if the parameters must be fixed before the input pair is known. Proposition~\ref{res:5.2} shows that two rational parameters suffice for all pairs when the depth may vary, and that one real parameter never suffices.

\section{The general classification}\label{sec:2}

Fix $\lambda>1$ and write
\[
X=(0,\infty),\qquad B=(\lambda,\infty),\qquad J=(1,\infty).
\]
Let $K:B\times X\to X$ satisfy

\begin{enumerate}
\item\label{ass:height} For each $b\in B$, $K_b(t)=K(b,t)$ is continuous and strictly increasing, with $K_b(0+)=1$ and $K_b(1)=b$.
\item\label{ass:base} For each $t>0$, $b\mapsto K_b(t)$ is continuous.
\end{enumerate}

We write $K_b(0)=1$ for use in proofs. Height zero is outside the algebra. All outputs belong to $J$, and every $z\in J$ occurs by taking $b>\max\{z,\lambda\}$ and using heights between zero and one. Individual height functions may be bounded.

An equivalence relation $E$ on $X$ is a \textbf{weak congruence} if
\[
a\,E\,b,\quad x\,E\,y,\quad a,b\in B
\quad\Longrightarrow\quad K_a(x)\,E\,K_b(y).
\]
A \textbf{strong congruence} is a weak congruence for which equivalent input pairs agree on whether the operation is defined. Since all positive heights are allowed, the extra condition is that $a\,E\,b$ implies $a\in B\iff b\in B$. We use ``nonidentity'' for any relation other than equality $\Delta_X$, including the universal relation when applicable.

Define the intervals and the set of common values
\[
I_t=\{K_b(t):b\in B\},\qquad
C=\{z\in J:I_t=\{z\}\text{ for some }t>0\}.
\]
For each $z\in C$ there is a unique corresponding height $s_z$. For $t\geq1$ the inequality $K_b(t)\geq b$ makes $I_t$ unbounded. Hence $0<s_z<1$, so $z=K_b(s_z)<b$ for every $b>\lambda$. Thus $z\leq\lambda$.

\begin{theorem}\label{res:2.1}
Under assumptions~\ref{ass:height} and~\ref{ass:base} the following statements hold.

\begin{enumerate}
\renewcommand{\labelenumi}{(\alph{enumi})}
\setlength{\itemsep}{3pt}
\item Every nonidentity weak congruence identifies all points of $B$.

\item Let $R$ be the equivalence relation generated by the pairs in $\bigcup_{t>0} I_t^2$. Its classes are the components of $J\setminus C$ and the singleton points in $C\cup(0,1]$. It is the least nonidentity weak congruence. For any one fixed $d\in B$, all nonidentity weak congruences are exactly the equivalence relations $E$ containing $R$ and satisfying
\[
x\,E\,y\Longrightarrow K_d(x)\,E\,K_d(y).
\]

\item Every nonidentity weak congruence collapses $J$ if and only if $C=\varnothing$. In that case
\[
\operatorname{Con}_{\mathrm{w}}(K)
=\{\Delta_X\}\cup\{E\in\operatorname{Eq}(X):J^2\subseteq E\}.
\]
Here $\operatorname{Eq}(X)$ denotes all equivalence relations on $X$.

\item Equality is the only strong congruence if and only if $\lambda\notin C$. If $\lambda\in C$, the greatest strong congruence has classes
\[
(0,s_\lambda],\qquad(s_\lambda,\lambda],\qquad B.
\]
In this case the strong congruences are exactly the weak congruences refining this partition.
\end{enumerate}
\end{theorem}

In lattice terminology, $R$ is the monolith of the weak congruence lattice. Part (d) also determines when finite chains of applications can distinguish all pairs by definedness, as we show in Section~\ref{sec:4}.

\subsection{Continuity and the first identified interval}\label{sec:2.1}

Separate continuity suffices for joint continuity here. At $(b,t)$ with $t>0$, bracket $t$ by nearby fixed heights and use monotonicity and continuity in $b$ at the two heights. At zero use the lower bound 1 and one small positive height. This proves joint continuity on $B\times[0,\infty)$.

\begin{lemma}\label{res:2.2}
Suppose $a,b\in B$ are distinct and $a\,E\,b$ for a weak congruence $E$. Then some $E$-class contains a right ray.
\end{lemma}

\begin{proof}
After interchanging the bases take $a<b$. Fix $d_0\in B$ and any $z>K_{d_0}(b)$. For $d\in[d_0,z]$ put
\[
U(d,t)=K_d(K_a(t)),\qquad V(d,t)=K_d(K_b(t)),\qquad 0\leq t\leq1.
\]
Both functions increase strictly in $t$, start at $d$, and have terminal values $K_d(a)$ and $K_d(b)$, respectively. For $W\in\{U,V\}$ let $r_W$ be the \textbf{last} $d\in[d_0,z]$ with $W(d,1)=z$. Such a point exists by continuity, since $W(d_0,1)<z<W(z,1)$. On $[r_W,z]$ there is a unique height $\tau_W(d)\in[0,1]$ with $W(d,\tau_W(d))=z$. It varies continuously by compactness and uniqueness, with endpoint values 1 and 0. The last crossing permits arbitrary oscillation in the base.

For $r_U\leq d<z$ we have $\tau_U(d)>0$ because $U(d,0)=d<z$. Thus compatibility in both positions gives
\[
z\,E\,V(d,\tau_U(d)).
\]
The continuous expression on the right starts strictly above $z$ and ends at $z$ when $d=z$. At that endpoint we use reflexivity alone. Thus the class contains a right neighborhood of $z$. Using $U(d,\tau_V(d))$ on $[r_V,z]$ gives a left neighborhood. This argument never takes a limit in $E$.

Each class restricted to $(K_{d_0}(b),\infty)$ is relatively open. Connectedness gives the conclusion. \end{proof}

\subsection{From a right ray to all bases}\label{sec:2.2}

\begin{lemma}\label{res:2.3}
For a weak congruence $E$, if an $E$-class $D$ contains a right ray, then $B\subseteq D$.
\end{lemma}

\begin{proof}
Put
\[
m=\inf\{r\geq\lambda:(r,\infty)\subseteq D\}.
\]
Then $(m,\infty)\subseteq D$. Suppose $m>\lambda$. Choose $e>m$. For some $t<1$ sufficiently close to 1 we have $K_e(t)>m$, whereas $K_m(t)<m$. Continuity gives $m<d<e$ with $K_d(t)<m$. All bases in $[d,e]$ belong to $D$, so all outputs at height $t$ there are equivalent to $K_e(t)$ and hence belong to $D$. They contain the interval from $K_d(t)$ to $K_e(t)$. Consequently $(r,\infty)\subseteq D$ for $r=\max\{\lambda,K_d(t)\}<m$, contradicting the definition of $m$. \end{proof}

\noindent\emph{Completion of the proof of Theorem~\ref{res:2.1}(a).}
For any $x<y$ with $x\,E\,y$, fix $d\in B$. Then $K_d(x)<K_d(y)$ are equivalent and exceed 1. Applying $K_d$ again gives distinct equivalent points exceeding $d$. Lemmas~\ref{res:2.2} and~\ref{res:2.3} prove Theorem~\ref{res:2.1}(a).

\subsection{Computing the least relation}\label{sec:2.3}

\begin{proof}[Proof of Theorem~\ref{res:2.1}(b)--(d)]
For $z\in C$ strict increase gives
\begin{equation}
\operatorname{sgn}(K_b(t)-z)=\operatorname{sgn}(t-s_z)
\label{eq:1}
\end{equation}
for every admissible base and positive height. Thus no $I_t$ crosses or meets a common value except as its singleton.

Every $z\in J\setminus C$ lies in the interior of some $I_t$. For $z\in B$ use $I_1=B$. For $1<z\leq\lambda$, solve $K_b(t_b)=z$ uniquely in $(0,1)$ for each $b$. Two of the $t_b$ differ. A height strictly between them gives outputs on opposite sides of $z$, and the intermediate value theorem in the base proves the claim.

Consequently $J\setminus C$ is open, and on each of its components the $R$-classes are relatively open. Connectedness and \eqref{eq:1} give exactly the stated classes. For any $d\in B$, points of a nonsingleton class exceed 1, so their images under $K_d$ lie in $B=I_1$. Thus $R$ is preserved by $K_d$. More generally if $E\supseteq R$ is preserved by this one map, then for $a,b\in B$ and $x\,E\,y$,
\[
K_a(x)\ R\ K_d(x)\ E\ K_d(y)\ R\ K_b(y).
\]
This proves weak compatibility. Conversely part (a) forces every nonidentity weak congruence to contain $R$, and preservation by $K_d$ follows by reflexivity. This proves (b). Part (c) follows since all outputs lie in $J$.

If $\lambda\notin C$, some $I_t$ contains points on both sides of $\lambda$. Every nonidentity weak congruence identifies such points. If $\lambda\in C$, \eqref{eq:1} at $z=\lambda$ gives the displayed three-class congruence directly, since every output exceeds $1>s_\lambda$. Every strong congruence must respect $B$ and its inverse image under $K_d$, namely $(s_\lambda,\infty)$. These two tests force refinement of the three classes and finish (d). \end{proof}

\section{Examples and scope of the hypotheses}\label{sec:3}

\begin{example}[an interval or a single common value]\label{res:3.1}
Fix $1<u\leq\lambda$ and put
\[
K_b(t)=
\begin{cases}
1+2t(u-1), &0<t\leq 1/2,\\
u+(2t-1)(b-u),&t\geq 1/2 .
\end{cases}
\]
Here the entire first branch is common, giving $C=(1,u]$. To obtain exactly one common value, replace the first branch with
\[
1+(u-1)(2t)^{b}.
\]
Now $C=\{u\}$. For $u<\lambda$ equality is the only strong congruence, yet the least nonidentity weak congruence separates $(1,u)$, $\{u\}$ and $(u,\infty)$. For $u=\lambda$ there is a nonidentity strong congruence. These examples distinguish the two necessary and sufficient criteria.
\end{example}

\begin{example}[bounded sections and shared initial segments]\label{res:3.2}
Set
\[
K_b(t)=
\begin{cases}
1+t(b-1),&0<t\leq1,\\
b+1-e^{1-t},&t>1 .
\end{cases}
\]
Each section in height is bounded and $C$ is empty. A different example, with pairs of bases sharing a whole initial segment, is obtained by putting $v_b=1+\min\{b-1,1\}/2$ for $\lambda<2$ and using the initial piecewise linear construction of Example~\ref{res:3.1} with $u=v_b$. Only $1<v_b<b$ is needed here, and $v_b$ may exceed $\lambda$. The sections for $b\geq2$ coincide up to height $1/2$, and $C$ is empty. Indeed each height in the first branch varies with bases below 2 and each later height varies with bases above 2. Some small heights never reach the base interval. Thus neither separation of all germs at zero nor escape into $B$ at every height is required.
\end{example}

\begin{example}[loss of strict increase]\label{res:3.3}
Let $K_b(t)=1+(b-1)\min\{t,1\}$. No positive height is constant in the base. Identifying just two different points of $(1,\lambda]$ and leaving the other classes singleton gives a strong congruence. The two points cannot be used as bases and give identical outputs as heights. Thus merely nondecreasing height sections do not suffice.
\end{example}

\begin{example}[loss of continuity in the base]\label{res:3.4}
Take $\lambda=2$. For $2<b\leq3$ put $K_b(t)=1+(b-1)t$. For $b>3$ put
\[
K_b(t)=
\begin{cases}
1+4t,&0<t\leq1/2,\\
3+(2t-1)(b-3),&t\geq1/2.
\end{cases}
\]
The sections are continuous and strictly increasing in height. The bases in $(2,3]$ alone give $C=\varnothing$. Nevertheless the partition with sole nonsingleton class $(3,\infty)$ is strong. For two bases above 3, the sections agree up through height $1/2$ and both outputs exceed 3 afterwards. Every height above 3 yields an output above 3 at every base. This also shows exactly where the connectedness argument can fail.
\end{example}

\begin{example}[loss of continuity in height]\label{res:3.5}
Take $\lambda=2$ and set $K_b(t)=1+(1-1/b)t$ for $0<t<1$ and $K_b(t)=b+t-1$ for $t\geq1$. Height sections are strictly increasing with a jump at 1. Every base section is continuous and nonconstant. The partition $(0,1),[1,2],(2,\infty)$ is strong, since the first height class yields outputs in the second class and all other heights yield outputs in the third. Thus none of the three assumptions of strict increase, height continuity and base continuity can simply be deleted from the general result.
\end{example}

\begin{example}[omitting the normalization at one]\label{res:3.6}
Let $K_b(t)=1+t$. The relation $x\,E\,y$ if and only if $x-y\in\mathbb Z$ is a weak congruence because translation preserves differences and the base is ignored. It identifies $1$ and $2$ but separates $b$ and $b+1/2$ for every $b\in B$.
\end{example}

\begin{example}[omitting the normalization at zero]\label{res:3.7}
Let $K_b(t)=bt$, so $K_b(0+)=0$. For any multiplicative subgroup $H$ of $X$, the relation $x\,E\,y$ if and only if $x/y\in H$ is a weak congruence, since $(ax)/(by)=(a/b)(x/y)$. With $H=2^{\mathbb Z}$ it identifies $b$ and $2b$ but separates $b$ and $3b$ for every $b\in B$. Thus keeping only one of the two normalizations, even with both continuity assumptions and strict increase, allows Theorem~\ref{res:2.1}(a) to fail.
\end{example}

\section{Kneser tetration and optimal definedness depth}\label{sec:4}

\subsection{The Kneser family}\label{sec:4.1}

For the original analytic iteration problem see Kneser~\cite{Kneser}. We use the normalized family of~\cite{KatoAbel}. Take $\eta=e^{1/e}$, $\lambda=\eta$ and $K_b=T_b$, the normalized real Kneser tetration with inverse $A_b$. We use
\[
T_b(0)=1,\qquad T_b(1)=b,\qquad T_b(t+1)=b^{T_b(t)}.
\]
The underlying set is $X$, and the domain of the partial operation is $B\times X$. The negative heights of the analytic extension are outside this domain. Theorem~D of~\cite{KatoAbel} gives joint real analyticity, hence joint continuity, and strict increase in height. For fixed $z>1$, Theorem~E of~\cite{KatoAbel}, in particular (1.8) and its consequence (8.7), gives $A_b(z)=k_b\ln z\,(1+o(1))$ with $k_b=A_b'(1)\to0$. Hence
\begin{equation}
A_b(z)\longrightarrow0\qquad (b\to\infty).
\label{eq:2}
\end{equation}
In particular $K_b(t)$ cannot be constant in $b$ at any fixed $t>0$, since otherwise $A_b(K_b(t))=t$ would contradict \eqref{eq:2}.

\begin{corollary}\label{res:4.1}
The weak congruences of positive-height Kneser tetration are equality and all equivalences containing $J^2$. Equality is its only strong congruence. In particular, the least nonidentity weak congruence has one class $J$ and singleton classes below or at 1.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{res:2.1} with $C=\varnothing$. \end{proof}

\subsection{Chains and definedness}\label{sec:chains}

A chain is a finite composition of maps of the following two forms, starting at the variable.
\[
\ell_c(w)=K_c(w)\quad(c\in B,\ w\in X),\qquad
\rho_s(w)=K_w(s)\quad(s\in X,\ w\in B).
\]
Depth counts all applications, including the final test. The empty chain is the identity on $X$, has depth zero and is always defined. A chain is undefined if any step is undefined. It separates two points if it is defined at exactly one of them. Parameters may depend on the pair. For a class of families, the optimal uniform depth is the least bound that works for every family in the class and every pair of distinct points of $X$.

For clarity, the characterization in~\cite[Theorem 5]{Kracht} can be seen directly for these chains. Write $x\sim y$ when all chains agree in definedness at $x,y$. The test $\rho_1$ detects membership in $B$. Prepending any one step to all chains shows that this step preserves $\sim$ whenever defined on both inputs. In particular, if $a,b\in B$, $a\sim b$ and $x\sim y$, then
\[
K_a(x)\sim K_b(x)\sim K_b(y).
\]
Here the first comparison uses $\rho_x$ and the second uses $\ell_b$. Thus $\sim$ is strong. Conversely, induction on depth shows that every strong congruence is contained in $\sim$. By Theorem~\ref{res:2.1}(d), every distinct pair can therefore be separated by a finite chain exactly when $\lambda\notin C$.

\begin{definition}[threshold height]\label{res:4.2}
Under the hypotheses of Theorem~\ref{res:2.1}, let $q(b)\in(0,1)$ be the unique solution of $K_b(q(b))=\lambda$. It exists by strict increase and the endpoint values. If $b_n\to b\in B$, every subsequential limit of $q(b_n)$ in $[0,1]$ solves the same equation at $b$ by joint continuity. Compactness and uniqueness give continuity of $q$. We will use
\[
K_b(t)\in B\iff t>q(b),\qquad
\lambda\notin C\iff q\text{ is nonconstant}.
\]
The second equivalence holds because a constant threshold is exactly a common height at which all bases give $\lambda$.
\end{definition}

\subsection{The sharp bound under growth}\label{sec:4.3}

\begin{theorem}\label{res:4.3}
In addition to the hypotheses of Theorem~\ref{res:2.1}, assume
\begin{equation*}
\lim_{b\to\infty}K_b(t)=\infty\qquad\text{for every }t>0.
\tag{G}\label{eq:G}
\end{equation*}
For every $x<y$ in $X$ there are positive rational parameters $c>\lambda$ and $s$ such that
\[
\rho_1\circ\rho_s\circ\ell_c
\]
separates $x$ and $y$. Even without \eqref{eq:G}, no chain of depth at most two with real parameters separates any pair $1\leq x<y\leq\lambda$.
\end{theorem}

\begin{proof}
For each $\varepsilon>0$, \eqref{eq:G} gives $K_b(\varepsilon)>\lambda$ eventually. Hence $q(b)\to0$.

Choose $c_0\in B$ with $a=K_{c_0}(x)>\lambda$. The set
\[
S=\{w\geq a:q(w)\geq q(a)\}
\]
contains $a$, is closed and is bounded because $q(a)>0$ and $q(w)\to0$. Put $u=\max S$. By continuity of $c\mapsto K_c(x)$ and \eqref{eq:G}, some $c\geq c_0$ satisfies $K_c(x)=u$. Strict increase in height gives $v=K_c(y)>u$. Maximality now gives
\[
q(v)<q(a)\leq q(u).
\]
Choose $q(v)<s<q(u)$. Then $K_u(s)<\lambda<K_v(s)$, so the first two steps exist for both inputs and the last step exists only for $y$. All inequalities needed for this conclusion are strict. By joint continuity they persist on an open neighborhood of $(c,s)$, which contains a rational pair.

For the lower bound, let $1\leq x<y\leq\lambda$. A first step $\rho_s$ fails on both inputs. A first step $\ell_c$ sends both to values at least $K_c(1)=c>\lambda$, so either kind of second step succeeds on both. Such pairs exist since $\lambda>1$. \end{proof}

\begin{corollary}\label{res:4.4}
For positive-height Kneser tetration the optimal uniform depth is three, both for real and for positive rational parameters.
\end{corollary}

\begin{proof}
Fix $t>0$ and any $z>1$. By \eqref{eq:2}, eventually $A_b(z)<t$, or equivalently $T_b(t)>z$. This proves \eqref{eq:G}, so Theorem~\ref{res:4.3} applies. \end{proof}

The threshold function is used only to choose parameters. The chain itself uses only the forward operation. Neither injectivity of $q$ on an interval nor distinct germs at zero are required.

\subsection{Sharp bounds from distinct right germs}\label{sec:4.4}

We say that distinct bases have \textbf{distinct right germs at zero} if for any $a\ne b$ in $B$ and any $\varepsilon>0$ there exists $0<t<\varepsilon$ with $K_a(t)\ne K_b(t)$. We also consider the condition
\begin{equation*}
\text{for every }x>0\text{ there is }c\in B\text{ with }K_c(x)>\lambda.
\tag{A}\label{eq:A}
\end{equation*}
Equivalently, $\inf_{b\in B}q(b)=0$. In particular \eqref{eq:A} already implies $\lambda\notin C$.

\begin{proposition}[separation using distinct germs]\label{res:4.5}
Assume the hypotheses of Theorem~\ref{res:2.1}, distinct right germs at zero and $\lambda\notin C$. Any two distinct bases can be separated at depth at most four. Any two distinct inputs can be separated at depth at most six, or at most five if \eqref{eq:A} holds. Positive rational parameters suffice throughout.
\end{proposition}

\begin{proof}
Fix distinct bases $a,b$. Choose $d_1<d_2$ in $B$ with $q(d_1)\ne q(d_2)$ and put
\[
r=\max\{w\in[d_1,d_2]:q(w)=q(d_1)\}.
\]
Continuity gives this maximum, and $r<d_2$. In particular $q(w)\ne q(r)$ throughout $(r,d_2]$. Fix $\lambda<d_0<d_1$. Since $K_d(1)=d$ and $K$ is uniformly continuous on $[d_0,r]\times[1,2]$, choose $0<\delta<1$ such that
\[
K_{d_0}(1+\delta)<r,\qquad
K_d(1+\delta)<d_2\quad(d_0\leq d\leq r).
\]

Choose $t>0$ so small that $K_a(t),K_b(t)$ are distinct and both in $(1,1+\delta)$. Write them in increasing order as $p<p'$. Then
\[
K_{d_0}(p)<r<K_r(p).
\]
Continuity in the base gives $d\in(d_0,r)$ with $K_d(p)=r$. Now
\[
r<K_d(p')<d_2,
\]
so the threshold heights at these two outputs differ. Choose $s$ strictly between them. The chain
\[
\rho_1\circ\rho_s\circ\ell_d\circ\rho_t
\]
separates $a,b$. This argument needs no interval of injectivity for $q$.

For arbitrary $x<y$, prepend two applications of $\ell_c$ with any $c\in B$. Indeed ${K_c(K_c(x))>K_c(1)=c}$, and strict increase preserves the distinction. Under \eqref{eq:A} one application suffices by choosing $K_c(x)>\lambda$. In every construction the intermediate bases lie strictly above $\lambda$ and the penultimate outputs lie strictly on opposite sides of $\lambda$. Joint continuity preserves these conditions on an open neighborhood of the parameters. A rational tuple in this neighborhood suffices. \end{proof}

\begin{lemma}[two-step criterion]\label{res:4.6}
Assume the hypotheses of Theorem~\ref{res:2.1}. For $u,v\geq1$, all chains of depth at most two agree in definedness at $u,v$ if and only if
\begin{equation}
u,v\in[1,\lambda]
\quad\text{or}\quad
u,v\in B\ \text{ and }\ q(u)=q(v).
\label{eq:3}
\end{equation}
\end{lemma}

\begin{proof}
The chain $\rho_1$ detects membership in $B$. A first step $\ell_d$ sends both points into $B$ since $K_d(1)=d$, so every second step succeeds. A first step $\rho_t$ fails on both points outside $B$. For two points in $B$ its outputs belong to $B$ precisely when $t>q(u)$ and $t>q(v)$, respectively. If the thresholds differ, take $t$ strictly between them and follow with $\rho_1$. If they coincide, every second step agrees in definedness. This proves \eqref{eq:3}. \end{proof}

\begin{lemma}[three steps on a tail]\label{res:4.7}
Under the hypotheses of Theorem~\ref{res:2.1}, suppose $\lambda=2$, $q(w)=1/2$ for $w\geq3$, and $K_w(t)=2+4(t-1/2)$ for $w>4$ and $1/2<t\leq3/4$. Assume also that $K_d(w)>3$ for every $d>2$ and $w>4$. Then all chains of depth at most three agree in definedness on $(4,\infty)$.
\end{lemma}

\begin{proof}
Every first step is defined throughout this interval. A step $\ell_d$ gives outputs above $3$, with equal thresholds. For $\rho_t$, strict increase and the prescribed middle piece give the following possibilities for $w_1,w_2>4$.
\[
\begin{array}{c|c}
\text{Height} & \text{Outputs at the two bases}\\ \hline
0<t\leq1/2 & K_{w_1}(t),K_{w_2}(t)\in(1,2]\\
1/2<t\leq3/4 & K_{w_1}(t)=K_{w_2}(t)=2+4(t-1/2)\\
t>3/4 & K_{w_1}(t),K_{w_2}(t)>3
\end{array}
\]
In every case \eqref{eq:3} applies to the output pair, so no continuation of depth at most two separates it. \end{proof}

\begin{theorem}[sharpness of the five-step bound]\label{res:4.8}
Over the class in Proposition~\ref{res:4.5} with \eqref{eq:A}, the optimal uniform depth is five for both positive rational and real parameters. In one such family no chain of depth at most four with real parameters separates $3/2$ and $2$.
\end{theorem}

\begin{proof}
Set $\lambda=2$ and, for $b>2$, put
\[
q(b)=\frac{\min\{b-2,1\}}{2},\qquad
h(b)=\frac{1+q(b)}{2},\qquad
m(b)=\min\left\{3,\frac{b+2}{2}\right\}.
\]
Define
\[
K_b(t)=
\begin{cases}
1+\left(t/q(b)\right)^b, & 0<t\leq q(b),\\[4pt]
2+(m(b)-2)\dfrac{t-q(b)}{h(b)-q(b)}, & q(b)<t\leq h(b),\\[12pt]
m(b)+(b-m(b))\dfrac{t-h(b)}{1-h(b)}, & h(b)<t\leq1,\\[6pt]
b+4(t-1), & t>1.
\end{cases}
\]

\emph{Verification of the hypotheses.} We have $0<q(b)<h(b)<1$ and $2<m(b)<b$. The successive values at $0,q(b),h(b),1$ are $1,2,m(b),b$, using the right limit at zero. The pieces are strictly increasing in height and agree at each join. Since the breakpoints and coefficients vary continuously with $b$, the formulas on the closed pieces of $B\times X$ paste to a jointly continuous function. In particular the prescribed $q$ is the threshold function.

As $b\downarrow2$, $q(b)\to0$, so for every $x>0$ some $b$ satisfies $q(b)<x$ and hence $K_b(x)>2$. For $a\ne b$ and $0<t<\min\{q(a),q(b)\}$,
\[
\frac{K_a(t)-1}{K_b(t)-1}
=\frac{q(b)^b}{q(a)^a}\,t^{a-b}.
\]
The ratio tends to zero or infinity as $t\downarrow0$, so the right germs differ. Thus Proposition~\ref{res:4.5} applies with \eqref{eq:A}. Growth \eqref{eq:G} fails since $K_b(1/4)=1+2^{-b}$ for $b\geq3$.

\emph{Lower bound.} Start at $x=3/2$ and $y=2$. Any first step $\rho_s$ fails on both. Every first step $\ell_c$ gives
\[
w_1=c+2>4,\qquad w_2=c+4>4.
\]
For $w>4$ we have $q(w)=1/2$, $h(w)=3/4$ and $m(w)=3$, giving the middle piece in Lemma~\ref{res:4.7}. Also $q$ is constant on $[3,\infty)$ and $K_d(w)=d+4(w-1)>14$ for $d>2$. By the lemma, no continuation of depth at most three separates $w_1,w_2$. This excludes every chain of depth at most four.

\emph{Attainment.} Proposition~\ref{res:4.5} gives the five-step upper bound under \eqref{eq:A}. For this pair an explicit separating chain is
\[
\rho_1\circ\rho_{1/6}\circ\ell_{9/4}\circ\rho_{1/4}\circ\ell_3.
\]
Its first three steps send the ordered pair successively to
\[
(5,7),\qquad (33/32,129/128),\qquad (19/8,73/32).
\]
Since
\[
q(73/32)=9/64<1/6<3/16=q(19/8),
\]
the fourth step sends only the second input above $2$. The final step is therefore defined only at the original input $2$. \end{proof}

\begin{theorem}[sharpness of the six-step bound]\label{res:4.9}
Over the full class in Proposition~\ref{res:4.5}, the optimal uniform depth is six for both positive rational and real parameters.
\end{theorem}

\begin{proof}
Modify the construction of Theorem~\ref{res:4.8}, keeping $\lambda=2$. Set
\[
q(b)=\frac{1+\min\{b-2,1\}}4,\qquad
h(b)=\frac{1+q(b)}2,\qquad
m(b)=\min\left\{3,\frac{b+2}2\right\}.
\]
Use the same two linear pieces between heights $q(b)$ and $1$ as in Theorem~\ref{res:4.8}, with these new breakpoints. Replace the first and last pieces by
\[
K_b(t)=
\begin{cases}
1+(t/q(b))^{1-1/b},&0<t\leq q(b),\\
b+8(t-1),&t>1.
\end{cases}
\]
The joins still have values $2,m(b),b$ and all slopes on the linear pieces are positive. The positive exponent gives strict increase and the right limit $1$ at zero. The same pasting argument gives joint continuity. Distinct bases give distinct exponents, so the ratio of the two increments above $1$ near zero is a positive constant times a nonzero power of $t$. Thus the right germs differ. The threshold is nonconstant with infimum $1/4$, so $\lambda\notin C$ and \eqref{eq:A} fails.

For $x=1/8$ and $y=1/4$, a first step $\rho_s$ fails on both. After any $\ell_c$, each output $p=K_c(z)$ for $z\in\{x,y\}$ satisfies
\[
\frac54<p<2.
\]
Indeed $1/4\leq z/q(c)<1$ and $0<1-1/c<1$, so the power strictly increases this ratio. Thus a second step $\rho_t$ also fails on both, while every $\ell_d$ gives
\[
K_d(p)=d+8(p-1)>2+8/4=4.
\]

For $w>4$ the middle piece remains $2+4(t-1/2)$ on $(1/2,3/4]$. For every $d>2$ we have ${K_d(w)=d+8(w-1)>3}$. Since $q=1/2$ on $[3,\infty)$, Lemma~\ref{res:4.7} excludes separation in the remaining three steps. Hence five steps do not suffice. Proposition~\ref{res:4.5} gives the upper bound of six.

\emph{Explicit separation.} A rational chain attaining this bound is
\[
\rho_1\circ\rho_{5/12}\circ\ell_{9/4}\circ\rho_{1/64}\circ\ell_3\circ\ell_3.
\]
The first two steps send $1/8$ to $u=3+8(1/4)^{2/3}$ and $1/4$ to $v=3+8(1/2)^{2/3}$. Cubing the positive increments gives $4<u<13/2$ and $v>8$. For $w=u,v$ the next two steps give
\[
F(w)=\frac94+\frac8{32^{1-1/w}}.
\]
The exact comparisons
\[
32^{1-1/u}<2^{55/13}<\frac{96}{5}<2^{35/8}<32^{1-1/v}
\]
follow from the bounds on $u,v$ and, for the middle inequalities, raising to powers $13$ and $8$, respectively. Hence $F(u)>8/3>F(v)>2$. For $z>2$, $q(z)>5/12$ exactly when $z>8/3$, with equality at $8/3$. Thus the fifth step sends only the second input above $2$, and the last step separates the pair. \end{proof}

\begin{corollary}[sharpness for bases]\label{res:4.10}
The four-step bound for distinct bases in Proposition~\ref{res:4.5} is also optimal, even under \eqref{eq:A}.
\end{corollary}

\begin{proof}
Theorem~\ref{res:4.8} gives a family satisfying \eqref{eq:A} in which Lemma~\ref{res:4.7} rules out separation of any distinct $w_1,w_2>4$ in at most three steps. Proposition~\ref{res:4.5} supplies the upper bound. \end{proof}

\subsection{Finite separation without a uniform bound}\label{sec:4.5}

\begin{theorem}[unbounded separation depths]\label{res:4.11}
There exists a single family satisfying the hypotheses of Theorem~\ref{res:2.1} and \eqref{eq:A}, with $q$ injective on an open interval, in which each distinct pair can be separated by a finite chain but no uniform depth suffices even with real parameters. Thus the distinct-germ hypothesis in Proposition~\ref{res:4.5} cannot be omitted.
\end{theorem}

\begin{proof}
Set $\lambda=2$ and $q(b)=\min\{b-2,1\}/2$. For all bases put $K_b(t)=b+4(t-1)$ when $t>1$. For $2<b<3$ use
\[
K_b(t)=
\begin{cases}
1+t/q(b),&0<t\leq q(b),\\[2pt]
2+(b-2)\dfrac{t-q(b)}{1-q(b)},&q(b)<t\leq1.
\end{cases}
\]
For $b\geq3$ put $t_b=(b-2)/(b-1)$ and use
\[
K_b(t)=
\begin{cases}
1+2t,&0<t\leq1/2,\\[2pt]
1/(1-t),&1/2<t\leq t_b,\\[2pt]
1+(b-1)t,&t_b<t\leq1.
\end{cases}
\]
For $b\geq3$ the pieces meet at values $2$ and $b-1$, with the middle interval empty at $b=3$. At that base both formulas from below extend to $1+2t$ for $0<t\leq1$. All sections are continuous and strictly increasing in height with the required endpoint values, and the formulas agree at every moving boundary. Thus the hypotheses of Theorem~\ref{res:2.1} hold. The threshold $q$ is strictly increasing on $(2,3)$ with infimum zero. All bases at least $3$ share the same right germ. Since $\lambda\notin C$, Section~\ref{sec:chains} gives finite separation for each distinct pair.

For every integer $k\geq0$, we claim that all chains of depth at most $k+2$ agree in definedness on $[k+3,\infty)$. For $k=0$ the claim follows from Lemma~\ref{res:4.6}, since $q$ is constant on $[3,\infty)$. Suppose the claim holds for $k$ and let $k+4\leq u\leq v$. Every first step is defined at both points. A step $\ell_d$ increases each value. For a step $\rho_t$, we have $t_u\leq t_v$, so if $t\leq t_u$ the two outputs coincide. If $t>t_u$, strict increase gives both outputs greater than
\[
K_u(t_u)=K_v(t_u)=u-1\geq k+3.
\]
In each case no continuation of depth at most $k+2$ separates the outputs. This proves the induction step. Taking $u=k+3$ and $v=k+4$ in the claim gives the required unboundedness. \end{proof}

\textbf{Summary of uniform bounds.} Each row gives the best bound over the indicated class under the hypotheses of Theorem~\ref{res:2.1}. The first four bounds are attained with positive rational parameters and cannot be improved with real parameters. For pairs of bases the bound remains four if \eqref{eq:A} is added.

\begin{center}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X l >{\raggedright\arraybackslash}p{.21\linewidth} >{\raggedright\arraybackslash}p{.235\linewidth}@{}}
\toprule
\textbf{Additional assumptions}&\textbf{Inputs}&\textbf{Optimal uniform depth}&\textbf{Reference}\\
\midrule
\eqref{eq:G} & All of $X$ & 3 & Theorem~\ref{res:4.3} \\
Distinct right germs and $\lambda\notin C$ & Bases only & 4 & Corollary~\ref{res:4.10} \\
Distinct right germs and \eqref{eq:A} & All of $X$ & 5 & Proposition~\ref{res:4.5} and Theorem~\ref{res:4.8} \\
Distinct right germs and $\lambda\notin C$ & All of $X$ & 6 & Proposition~\ref{res:4.5} and Theorem~\ref{res:4.9} \\
$\lambda\notin C$ alone & All of $X$ & Finite for each pair, unbounded in general & Section~\ref{sec:chains} and Theorem~\ref{res:4.11} \\
\bottomrule\end{tabularx}\end{center}

\section{Ordinary exponentiation}\label{sec:5}

The partial operation $K_b(t)=b^t$ with $b>\lambda>1$ satisfies Theorem~\ref{res:2.1} with $C=\varnothing$. It also satisfies \eqref{eq:G}, so Theorem~\ref{res:4.3} gives optimal uniform depth three. By Theorem~\ref{res:2.1}(c), any equivalence on $(0,1]$ extends to a weak congruence by adding $J$ as a single class. Allowing every positive base leaves only six congruences.

\begin{proposition}\label{res:5.1}
On $X$ with the single binary operation $P(x,y)=x^y$ there are exactly six congruences. They are equality and the five coarsenings of the partition
\[
(0,1),\qquad \{1\},\qquad (1,\infty).
\]
On the subalgebra $J$ there are exactly two congruences.
\end{proposition}

\begin{proof}
From $a\,E\,b$ with $0<a<b$ let $r=b/a$. Exponentiating the common base $u^{1/a}$ gives $u\,E\,u^r$ for every $u>0$. Using these two points as exponents of $w^{1/u}$ gives
\[
w\,E\,w^{u^{r-1}}.
\]
The exponent on the right runs through $X$. Each of the two open intervals of the displayed partition therefore lies in one class. Conversely, the block of $x^y$ is the block of $x$ for every positive $y$, proving compatibility of every coarsening. On $J$ the same substitutions are allowed for $u,w>1$, and every $z>w>1$ has $z=w^s$ for some $s>1$. Thus any unequal equivalent pair collapses $J$. \end{proof}

We now return to the partial operation with $B=(\lambda,\infty)$. A chain uses a parameter set $P\subseteq X$ if every step is $\ell_c$ with $c\in P\cap B$ or $\rho_s$ with $s\in P$. We count distinct parameter values, allowing the same value in either position and any number of repetitions.

\begin{proposition}[minimum number of fixed parameters]\label{res:5.2}
Let $\lambda>1$ and $K_b(t)=b^t$ for $b>\lambda$ and $t>0$. For any integer $c>\lambda$, the fixed set
\[
P=\{c,1/(c+1)\}
\]
suffices to separate every pair of distinct points of $X$ by a finite chain. No singleton set of positive real parameters suffices. Thus the minimum is two for both rational and real parameters.
\end{proposition}

\begin{proof}
Fix $c$ before choosing $0<x<y$. Put $\sigma=1/(c+1)$. Two applications of $\ell_c$ give
\[
\lambda<c<u=c^{c^x}<v=c^{c^y}.
\]
We seek nonnegative integers $m,n$ such that
\begin{equation}
\frac{\ln\lambda}{\ln v}
<\theta=c^m\sigma^n<
\frac{\ln\lambda}{\ln u}.
\label{eq:4}
\end{equation}
Both endpoints belong to $(0,1)$, and the strict inequalities are equivalent to $u^\theta<\lambda<v^\theta$.

\emph{Choice of exponents.} Take logarithms to base $c+1$ in \eqref{eq:4}. Writing $L<U<0$ for the logarithms of the endpoints and $\alpha=\ln c/\ln(c+1)$, we need $L<m\alpha-n<U$. The number $\alpha$ is irrational, since otherwise two positive integer powers of the coprime integers $c$ and $c+1$ would be equal.

Choose an integer $N$ with $1/N<U-L$. Partition $[0,1)$ into $N$ equal half-open intervals. Two of the $N+1$ fractional parts of $i\alpha$ for $0\leq i\leq N$ lie in the same interval. Subtract the term of smaller index from that of larger index. The difference has the form
\[
\beta=j\alpha-k,\qquad j\geq1,\quad k\geq0,\quad 0<|\beta|<U-L,
\]
where $k$ is the difference of the integer parts, nonnegative because $\alpha>0$. Irrationality excludes zero.

If $\beta<0$, take the first positive integer $h$ with $h\beta<U$. Minimality gives $(h-1)\beta\geq U$, also valid for $h=1$ since $0>U$. Thus $L<U+\beta\leq h\beta<U$, so $(m,n)=(hj,hk)$ works.

If $\beta>0$, choose an integer $D>-L$ and take the first positive integer $h$ with ${-D+h\beta>L}$. Minimality gives $-D+(h-1)\beta\leq L$, also valid for $h=1$ since $-D<L$. Thus $L<-D+h\beta\leq L+\beta<U$, so $(m,n)=(hj,hk+D)$ works. This proves \eqref{eq:4} with nonnegative counts in both cases.

\emph{Definedness along the chain.} Use the chain
\[
\rho_c\circ\rho_\sigma^{\,n}\circ\rho_c^{\,m}\circ\ell_c\circ\ell_c,
\]
where superscripts denote repeated composition and zero repetitions give the identity. For $v$, the first $m$ power steps increase the value and the next $n$ decrease it to $v^\theta>\lambda$. Every intermediate value is therefore at least $\min\{v,v^\theta\}>\lambda$. The final $\rho_c$ is defined. For $u$, either an earlier step fails or the input to the final $\rho_c$ is $u^\theta<\lambda$, so the chain is undefined. The order of the power steps ensures that the larger input stays admissible throughout.

\emph{Minimality.} If $P=\{r\}$ with $r>\lambda$, then for every $w\in B$ we have $r^w>r>\lambda$ and $w^r>w>\lambda$. Both allowed maps preserve $B$, so every chain is defined on all of $B$. If $0<r\leq\lambda$, only $\rho_r$ is available. Every nonempty chain then fails at every point of $(0,\lambda]$. The empty chain is defined everywhere. Neither case permits separation of all pairs. \end{proof}

\section{Further questions}\label{sec:6}

The proof of Theorem~\ref{res:2.1} separates the identification of all bases from the computation of the fixed-height images. It would be useful to characterize families with discontinuous base dependence for which the first conclusion still holds.

For a fixed finite parameter set and a fixed depth bound there are only finitely many chains, so their definedness patterns cannot distinguish all points of $X$. Proposition~\ref{res:5.2} shows that two parameters suffice for restricted exponentiation when the depth may depend on the pair. For positive-height Kneser tetration, does some finite parameter set suffice to separate every distinct pair by a finite chain?

\section*{AI use}
ChatGPT (GPT-6.3 Astra), including the use of Codex, was used for the mathematical investigation, proof construction and verification, literature searches, drafting and revision, and preparation and checking of the LaTeX source and PDF. It supplied the compact-set proof of Theorem~\ref{res:4.3} and the last-crossing proof of Proposition~\ref{res:4.5}, constructed and verified the sharpness examples in Theorems~\ref{res:4.8} and~\ref{res:4.9}, and checked the six-step chain by exact inequalities. It reduced the parameter set in Proposition~\ref{res:5.2} to two, proved minimality and supplied the direct construction of nonnegative exponent counts.

Claude Opus 5.6 provided AI review of successive drafts. It proposed the sharp depth-three bound and a proof, supplied Examples~\ref{res:3.6} and~\ref{res:3.7}, and proposed and proved the strengthened bounds of Proposition~\ref{res:4.5} and the unbounded-depth example of Theorem~\ref{res:4.11}. It also suggested the explicit six-step chain, sharpness for bases and a finite-parameter construction for restricted exponentiation. ChatGPT checked these arguments.

\end{document}